\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,dsfont}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Cutoff for the infinite-temperature Davies dynamics of the toric code},pdfauthor={Yan Ru Pei},pdfkeywords={cutoff phenomenon, Davies generator, toric code, quantum Markov semigroup, mixing time, diamond norm, tensor powers, chi-squared divergence}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathcal H}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathsf G}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathds 1}
\newcommand{\dmd}{\diamond}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\Ein}{E_{\mathrm{in}}}
\newcommand{\Eout}{E_{\mathrm{out}}}
\newcommand{\sig}{\hat\sigma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spec}{spec}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter\@secpenalty=0 \@beginparpenalty=0 \@endparpenalty=0 \@itempenalty=0 \makeatother
\title{Cutoff for the infinite-temperature Davies dynamics\\of the toric code}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the Davies dynamics of Kitaev's toric code on the \(L\times L\) torus, at infinite temperature and with a constant jump rate \(h_0\), exhibits cutoff at time \(\frac{1}{16h_0}\log n\), where \(n=2L^2\) is the number of qubits, with a window of order one. The cutoff holds for the worst-case trace distance and for the diamond distance, in which the input may be entangled with an arbitrary reference system. At time \(\frac{1}{16h_0}\log n+s\) the diamond distance is at most \(\frac12(\exp(5e^{-16h_0s})-1)^{1/2}+o(1)\); the constant \(5\) counts the Pauli operators per qubit that decay at the slowest rate \(8h_0\), and four of the five are coherences rather than functions of the syndromes. From every code state the trace distance is at least \(2\G(\frac12e^{-8h_0s})-1-o(1)\), with \(\G\) the standard normal distribution function. The proof reduces the dynamics on each Pauli coset to a classical pair-toggle operator on syndromes, bounds the distance by a \(\chi^2\) sum over Pauli operators that allows a reference system, and controls that sum with a Peierls-type lemma, which also handles the hopping of excitations inside clusters. The same \(\chi^2\) bound shows that tensor powers of any primitive quantum Markov semigroup with gap \(\lambda\) have cutoff at \((\log n)/(2\lambda)\) for entangled inputs and in diamond norm, which answers a question of Kastoryano, Reeb and Wolf; for generators satisfying detailed balance, the case without a reference system follows from a bound of Szehr, Reeb and Wolf. At positive temperature we prove that the classical syndrome dynamics has nonnegative off-diagonal coefficients in a biased Fourier basis whenever the hopping rate is at least the geometric mean of the creation and annihilation rates, as for the heat-bath, Metropolis and square-root rules.
\end{abstract}
\section{Introduction and main results}\label{sec:intro}

A sequence of Markov chains exhibits cutoff if its distance to equilibrium falls from close to \(1\) to close to \(0\) within a window of times that is short compared with the mixing time \cite{ad,diaconis}. Kastoryano, Reeb and Wolf introduced the notion for semigroups of quantum channels. They proved cutoff for tensor powers of a fixed semigroup, for separable inputs when the stationary state has full rank and for all inputs when it is pure, and for the dissipative preparation of graph states, which is unitarily equivalent to such a tensor power \cite[Propositions~9--11]{krw}. Cutoff has since been proved for quadratic fermionic Lindbladians \cite{vernier} and for quantum L\'evy processes on compact quantum groups \cite{ftw}.

Davies generators \cite{davies} describe the thermalization of a quantum system weakly coupled to a bath, and they are the standard quantum Gibbs samplers for commuting Hamiltonians \cite{kb}. For Kitaev's toric code \cite{kitaev}, the Davies generator has a spectral gap independent of the system size \cite{afh}; spectral-gap bounds for general stabilizer Hamiltonians are given in \cite{temme-stab}, and a modified logarithmic Sobolev inequality with size-independent constant, valid at every positive temperature, gives mixing in time \(O(\log n)\) \cite{scg}. We prove cutoff, with a window of order one, for the toric code at infinite temperature. To our knowledge this is the first cutoff theorem for the Davies dynamics of an interacting quantum Hamiltonian, and the first for a topologically ordered one. For a classical spin Hamiltonian coupled to the bath through single-spin flips, the Davies dynamics restricted to diagonal states is a spin-flip dynamics of Glauber type, and Lubetzky and Sly proved cutoff for Glauber dynamics of classical spin systems at high temperature \cite{ls-cpam,ls-jams}.

\subsection{The model}

Let \(L\ge3\) and let \(\Lambda_L=(\mathbb Z/L\mathbb Z)^2\) be the discrete torus, with vertex set \(V\), edge set \(E\) and plaquette set \(F\). One qubit sits on each edge, so \(\cH=(\C^2)^{\otimes E}\) and the number of qubits is \(n=\abs E=2L^2\). For a vertex \(v\) and a plaquette \(p\), with \(\partial p\) the set of the four edges of \(p\), put
\[
 A_v=\prod_{e\ni v}X_e,\qquad B_p=\prod_{e\in\partial p}Z_e,\qquad H_L=-\sum_{v\in V}A_v-\sum_{p\in F}B_p .
\]
For an edge \(e\), let \(p_e,p'_e\) be the two plaquettes containing it and \(u_e,u'_e\) its endpoints.

We use the Davies generator in the form of Stengele et al.\ \cite[eqs.~(1.9)--(1.12) of arXiv v2]{scg}, placed on the torus. In the Heisenberg picture, \(\cL=\sum_{e\in E}(\cL^X_e+\cL^Z_e)\) with
\[
 \cL^X_e(O)=\sum_{\omega}h(\omega)\Big(P^X_{e,\omega}X_eOX_eP^X_{e,\omega}-\tfrac12\{P^X_{e,\omega},O\}\Big),
\]
where \(P^X_{e,\omega}\) is the spectral projection of \(-2(B_{p_e}+B_{p'_e})\) for the eigenvalue \(\omega\in\{-4,0,4\}\). The term \(\cL^Z_e\) is defined in the same way with \(Z_e\) and the stars \(A_{u_e},A_{u'_e}\). The rates are positive and satisfy the detailed-balance condition \(h(-\omega)=e^{-\beta\omega}h(\omega)\) at inverse temperature \(\beta\). Except in Section~\ref{sec:positive}, we take \(\beta=0\) and \emph{constant} rates \(h(\omega)\equiv h_0>0\). Since \(\sum_\omega P^X_{e,\omega}=I\), the dissipator then reads
\begin{equation}\label{eq:pinching}
 \cL^X_e(O)=h_0\big(\mathcal D^X_e(X_eOX_e)-O\big),\qquad \mathcal D^X_e(Y)=\sum_\omega P^X_{e,\omega}YP^X_{e,\omega}.
\end{equation}

\begin{remark}[Scope]\label{rem:scope}
At \(\beta=0\), detailed balance reads \(h(-\omega)=h(\omega)\). It also allows symmetric rates with \(h(\pm4)\ne h(0)\), for which \(\eqref{eq:pinching}\) fails and the random-Clifford form of Lemma~\ref{lem:clifford} below is not available. Our results cover only constant rates. These include the infinite-temperature limits of the heat-bath rule (\(h_0=\frac12\)) and of the Metropolis and square-root rules (\(h_0=1\)).
\end{remark}

Let \(\cL_*\) be the adjoint of \(\cL\) for the Hilbert--Schmidt inner product, \(\Phi_t=e^{t\cL_*}\) the Schr\"odinger-picture semigroup, \(\rho_\infty=I/2^n\) its invariant state, and \(\Phi_\infty(X)=\tr(X)\,\rho_\infty\). Define
\[
 d(t)=\sup_{\rho}\tfrac12\norm{\Phi_t(\rho)-\rho_\infty}_1,\qquad
 d^\dmd(t)=\tfrac12\norm{\Phi_t-\Phi_\infty}_\dmd ,
\]
where the supremum runs over states on \(\cH\). By Lemma~\ref{lem:diamond},
\begin{equation}\label{eq:dmd-ref}
 d^\dmd(t)=\sup_{R}\ \sup_{\rho}\ \tfrac12\norm{(\Phi_t\otimes\id_R)(\rho)-\rho_\infty\otimes\tr_\cH\rho}_1 ,
\end{equation}
the suprema running over finite-dimensional Hilbert spaces \(R\) and states \(\rho\) on \(\cH\otimes R\). Thus \(d^\dmd\) is the worst-case distance for inputs entangled with an arbitrary reference system. Clearly \(d\le d^\dmd\). Both are nonincreasing in \(t\), because \(\Phi_{t+u}-\Phi_\infty=(\Phi_t-\Phi_\infty)\circ\Phi_u\) and \(\Phi_u\) is a channel. Put \(\tmix(\varepsilon)=\inf\{t\ge0:d(t)\le\varepsilon\}\), and define \(\tmix^\dmd(\varepsilon)\) in the same way with \(d^\dmd\). A \emph{code state} is a state supported on the four-dimensional ground space of \(H_L\). Write \(\G\) for the standard normal distribution function.

\subsection{Main results}

\begin{theorem}[Cutoff at infinite temperature]\label{thm:main}
Consider the generator \(\cL\) at \(\beta=0\) with constant rate \(h(\omega)\equiv h_0>0\), given by \eqref{eq:pinching}. Let \(L\ge3\), \(n=2L^2\) and \(t_n=\frac{1}{16h_0}\log n\).
\begin{enumerate}
\item[(a)] \emph{Explicit lower bound.} For every \(s\in\R\) with \(t_n+s\ge0\) and every code state \(\rho_0\),
\[
 \tfrac12\norm{\Phi_{t_n+s}(\rho_0)-\rho_\infty}_1\ \ge\ 1-24\,e^{16h_0s}.
\]
\item[(b)] \emph{Gaussian lower profile.} For every fixed \(s\in\R\), as \(L\to\infty\),
\[
 \inf_{\rho_0}\tfrac12\norm{\Phi_{t_n+s}(\rho_0)-\rho_\infty}_1\ \ge\ 2\G\big(\tfrac12e^{-8h_0s}\big)-1-o(1),
\]
the infimum running over code states.
\item[(c)] \emph{Upper bound with a reference system.} There are absolute constants \(t_0,C_*<\infty\) such that, whenever \(L\ge15\) and \(h_0(t_n+s)\ge t_0\),
\[
 d(t_n+s)\ \le\ d^\dmd(t_n+s)\ \le\ \tfrac12\Big(\exp\big(5e^{-16h_0s}+C_*n^{-1/8}e^{-18h_0s}\big)-1\Big)^{1/2}.
\]
\item[(d)] \emph{Cutoff with a window of order one.} For every \(\varepsilon\in(0,1)\) and every \(L\ge3\),
\[
 \tmix(\varepsilon)\ \ge\ t_n-\frac{1}{16h_0}\log\frac{24}{1-\varepsilon} .
\]
Moreover there is \(L_0(\varepsilon)\) such that for all \(L\ge L_0(\varepsilon)\),
\[
 \tmix(\varepsilon)\ \le\ \tmix^\dmd(\varepsilon)\ \le\ t_n+\frac{1}{16h_0}\log\frac{6}{\log(1+4\varepsilon^2)} .
\]
\end{enumerate}
\end{theorem}

In particular, for \(\varepsilon<\frac12\) and \(L\ge L_0(\varepsilon)\), both \(\tmix(\varepsilon)-\tmix(1-\varepsilon)\) and \(\tmix^\dmd(\varepsilon)-\tmix^\dmd(1-\varepsilon)\) are at most \(\frac1{16h_0}\big(\log\frac{6}{\log(1+4\varepsilon^2)}+\log\frac{24}{\varepsilon}\big)=O(\log\frac1\varepsilon)\).

\begin{remark}[The constant \(5\) and the coherences]\label{rem:five}
The Pauli operators that decay most slowly are, by Lemma~\ref{lem:peierls}, exactly the \(5n\) operators
\[
 B_p,\quad A_v,\quad X_e,\quad X_eB_{p_e}B_{p'_e},\quad Z_e,\quad Z_eA_{u_e}A_{u'_e}\qquad(p\in F,\ v\in V,\ e\in E),
\]
and each of them satisfies \(\norm{e^{t\cL}(P)}_\infty=e^{-8h_0t}\) exactly. At time \(t_n+s\) they contribute exactly \(5e^{-16h_0s}\) to the Pauli sum of Corollary~\ref{cor:paulisum}, so no bound on that sum can lower the constant \(5\) in (c). Only \(n\) of these operators are functions of the syndromes; the other \(4n\) are coherences, and they decay exactly as fast as the syndromes. There is therefore no separation of time scales between the classical and the quantum parts of the dynamics. The limiting profiles of \(d\) and \(d^\dmd\), if they exist, lie between the bounds (b) and (c); we do not determine them, nor whether code states are the worst initial states.
\end{remark}

\begin{remark}
The lower profile in (b) has the same form as the cutoff profile of the random walk on the hypercube found by Diaconis, Graham and Morrison \cite{dgm}. The logical operators of the code need no separate treatment: they are among the Pauli operators of the sum in Proposition~\ref{prop:sum}, and they decay at rate at least \(2Lh_0\) (case A in the proof of Lemma~\ref{lem:peierls}).
\end{remark}

Our second result concerns tensor powers of a fixed semigroup. Let \(\cL\) be a Liouvillian on \(M_d\), that is, the Schr\"odinger-picture generator of a semigroup \(T_t=e^{t\cL}\) of channels, and assume that \(\cL\) is \emph{primitive} \cite[p.~3]{krw}: \(0\) is a simple eigenvalue and the stationary state \(\sigma\) has full rank. Its gap is \(\bar\lambda=\min\{-\mathrm{Re}\,\lambda:\lambda\in\spec\cL\setminus\{0\}\}>0\). Let \(k+1\) be the largest size of a Jordan block of \(\cL\) for an eigenvalue with real part \(-\bar\lambda\), and \(T_\phi(\rho)=\sigma\tr\rho\). For \(n\ge1\) set
\[
 \eta_n(t)=\tfrac12\norm{T_t^{\otimes n}-T_\phi^{\otimes n}}_\dmd
 =\sup_R\sup_\rho\tfrac12\norm{(T_t^{\otimes n}\otimes\id_R)(\rho)-\sigma^{\otimes n}\otimes\tr_{(\C^d)^{\otimes n}}\rho}_1 ,
\]
with \(R\) and \(\rho\) as in \eqref{eq:dmd-ref}; the equality is Lemma~\ref{lem:diamond}. Write \(\langle A,B\rangle_\sigma=\tr(A\sigma^{1/2}B\sigma^{1/2})\), a real inner product on Hermitian matrices, and \(T_t^\dagger\) for the Heisenberg picture.

\begin{theorem}[Tensor powers with entangled inputs]\label{thm:tensor}
Let \(\cL\) be a primitive Liouvillian on \(M_d\) as above.
\begin{enumerate}
\item[(a)] Let \(F_0=I,F_1,\dots,F_{d^2-1}\) be a basis of Hermitian matrices, orthonormal for \(\langle\cdot,\cdot\rangle_\sigma\), and \(c(t)=\sum_{\alpha\ge1}\norm{T^\dagger_t(F_\alpha)}_\infty^2\). Then for all \(n\ge1\) and \(t\ge0\),
\[
 \eta_n(t)\le\tfrac12\big(e^{n\,c(t)}-1\big)^{1/2},\qquad c(t)\le C_\cL(1+t)^{2k}e^{-2\bar\lambda t},
\]
with \(C_\cL<\infty\) depending only on \(\cL\) and the basis.
\item[(b)] Let \(\bar t_n=\log n/(2\bar\lambda)\). Then \(\eta_n(r\bar t_n)\to1\) for \(0<r<1\) and \(\eta_n(r\bar t_n)\to0\) for \(r>1\). So \(T_t^{\otimes n}\) has cutoff at \(\bar t_n\) in diamond norm, and in trace norm for arbitrary, possibly entangled, inputs.
\item[(c)] If \(k=0\), then for all \(n\ge1\) and \(s\in\R\) with \(\bar t_n+s\ge0\),
\[
 1-\exp\big(-\tfrac12\ell_\cL^2e^{-2\bar\lambda s}\big)\ \le\ \eta_n(\bar t_n+s)\ \le\ \tfrac12\big(\exp(C_\cL e^{-2\bar\lambda s})-1\big)^{1/2},
\]
where \(\ell_\cL>0\) is the constant of \cite[Theorem~3]{krw}; the window is of order one.
\end{enumerate}
\end{theorem}

Kastoryano, Reeb and Wolf proved (b) for separable inputs \cite[Proposition~9]{krw} and asked whether the separable-input assumption is necessary \cite[p.~9]{krw}. Theorem~\ref{thm:tensor} shows that it is not. For generators that satisfy the detailed-balance condition \(\sqrt\sigma\,T_t^\dagger(X)\sqrt\sigma=T_t(\sqrt\sigma X\sqrt\sigma)\), this already follows from a spectral bound of Szehr, Reeb and Wolf \cite[Proposition~V.3, eq.~(27) of arXiv v2]{srw}: applied to \(T_t^{\otimes n}\), whose eigenvectors are tensor products, together with \(\abs{\tr(Y^\dagger Z)}\le\norm{Y}_\infty\) for a state \(Z\), it gives \(\norm{T_t^{\otimes n}(\rho)-\sigma^{\otimes n}}_1^2\le\exp(nCe^{-2\bar\lambda t})-1\) for every state \(\rho\) on \((\C^d)^{\otimes n}\). Theorem~\ref{thm:tensor} adds three things: no detailed balance is assumed, so \(\cL\) may be non-normal; a reference system of any dimension is allowed, which gives the diamond norm; and the window is of order one when \(k=0\). For detailed-balance generators \(k=0\) always holds, and the window also follows from \cite[eq.~(27)]{srw} together with \cite[eq.~(8)]{krw}. So the window is new only for non-reversible generators whose gap eigenvalues are semisimple. The proof is short. It bounds the \(\chi^2\)-divergence of Temme et al.\ \cite{tkrwv}, taken with respect to \(\sigma\otimes\rho_R\), by a sum over a basis orthonormal for \(\langle\cdot,\cdot\rangle_\sigma\); this bound holds for entangled inputs and is multiplicative under tensor powers. By contrast, Kastoryano and Temme \cite[Section~V, before Lemma~25 of arXiv v2]{kt} point out that, in the quantum setting, the tensorization of logarithmic Sobolev inequalities is not guaranteed, because of entangled inputs.

\subsection{Positive temperature}

At \(\beta>0\) we prove one structural fact, in Section~\ref{sec:positive}. On functions of the syndromes, the Davies generator acts as a classical chain in which each bond creates or annihilates a pair of excitations, or moves an excitation. Lemma~\ref{lem:positivity} shows that, in the basis of characters biased by \(\tanh\beta\), this generator has nonnegative off-diagonal coefficients whenever the hopping rate is at least the geometric mean of the creation and annihilation rates. This holds at every \(\beta\) for the heat-bath, Metropolis and square-root rules. In that basis the syndrome dynamics is a linear system with nonnegative hopping, branching and merging coefficients. Section~\ref{sec:positive} ends with an outlook on cutoff at small positive \(\beta\); we do not prove it here.

\subsection{Ideas of the proofs}

\emph{Structure.} At infinite temperature each dissipator is \(h_0\) times the difference between a random-unitary channel and the identity; the channel applies \(X_e\), then a uniformly random power of the Clifford unitary \(e^{i\pi(B_{p_e}+B_{p'_e})/4}\) (Lemma~\ref{lem:clifford}). Consequently, for every Pauli operator \(P\), the operators \(P f(\sig)\), with \(f\) a function of the syndromes, form an invariant subspace, on which \(\cL\) acts as a classical pair-toggle operator twisted by signs and by a constraint (Lemma~\ref{lem:coset}). An exact product formula gives \(\norm{e^{t\cL}(P)}_\infty\) in terms of the clusters of excitations created by \(P\) (Lemma~\ref{lem:product}).

\emph{Upper bound.} A \(\chi^2\) bound in the spirit of \cite{tkrwv,srw}, which allows a reference system, reduces \(d^\dmd(t)\) to \(\frac12(\sum_{P\ne I}\norm{e^{t\cL}(P)}_\infty^2)^{1/2}\) (Corollary~\ref{cor:paulisum}). Inside a cluster, excitations can hop; a pairing bound for these hopping operators (Lemma~\ref{lem:pairing}) gives each Pauli operator a decay exponent \(w(P)\). A Peierls-type lemma (Lemma~\ref{lem:peierls}) shows that \(w\ge8\) with equality exactly on the \(5n\) operators of Remark~\ref{rem:five}, that \(w\ge9\) otherwise, that \(w\) grows linearly with the support, and that it is additive over well-separated supports. The Pauli sum then becomes a polymer sum.

\emph{Lower bound.} From a code state the law of the syndromes is explicit: the plaquette and star eigenvalues are products of independent edge signs. A second-moment bound for \(W=\sum_pB_p+\sum_vA_v\) gives (a), and a central limit theorem by Stein's method \cite{ross} gives (b).

\emph{Classical precedent.} The syndromes alone, together with the homology class, perform at \(\beta=0\) a random walk on an abelian group with \(2n\) generators. For this classical walk alone, the location, a window of order one and profile bounds follow from elementary Fourier and second-moment computations; the existence of cutoff also follows from the recent criterion of Blachar, Hermon and Salez \cite[Corollary~2]{bhs}, and their Theorem~1 gives a window \(O(\sqrt{\log n})\). Theorem~\ref{thm:main} adds the coherences and the reference system: the window of order one and the profile bounds hold for the full quantum distances \(d\) and \(d^\dmd\). The methods of Lubetzky and Sly for Glauber dynamics \cite{ls-cpam,ls-jams} do not apply directly here, since a pair-toggle chain adds randomness at each update rather than overwriting a spin.

\emph{Organization.} Section~\ref{sec:structure} proves the structural lemmas, Section~\ref{sec:chi2} the \(\chi^2\) bounds, Section~\ref{sec:peierls} the Peierls lemma and Theorem~\ref{thm:main}(c),(d), and Section~\ref{sec:lower} Theorem~\ref{thm:main}(a),(b). Section~\ref{sec:tensor} proves Theorem~\ref{thm:tensor}, and Section~\ref{sec:positive} treats positive temperature.

\section{Structure at infinite temperature}\label{sec:structure}

\subsection{Notation}

\emph{Pauli operators.} For \(x,z\subseteq E\) let \(P(x,z)=i^{\abs{x\cap z}}\prod_{e\in x}X_e\prod_{e\in z}Z_e\). These \(4^n\) operators are Hermitian and unitary, and \(\tr(PQ)=2^n\delta_{PQ}\); write \(\cP\) for their set and \(\supp P(x,z)=x\cup z\). The \emph{syndrome} of \(P=P(x,z)\) is the pair
\[
 d_F(P)=\{p\in F:\abs{x\cap\partial p}\text{ odd}\},\qquad d_V(P)=\{v\in V:\abs{z\cap\delta v}\text{ odd}\},
\]
where \(\delta v\) is the set of edges at \(v\). Thus \(PB_qP=(-1)^{[q\in d_F(P)]}B_q\) and \(PA_vP=(-1)^{[v\in d_V(P)]}A_v\).

\emph{Syndrome functions.} For \(s=(s_F,s_V)\in\F^F\times\F^V\), let \(\Pi_s\) be the joint spectral projection on which \(B_p=(-1)^{s_F(p)}\) and \(A_v=(-1)^{s_V(v)}\) for all \(p,v\). As is standard \cite{kitaev}, \(\Pi_s\ne0\) exactly when \(s_F\) and \(s_V\) both have even weight, and then \(\tr\Pi_s=4\). Call such \(s\) \emph{valid}. For a function \(f\) on valid syndromes, put \(f(\sig)=\sum_{s\text{ valid}}f(s)\Pi_s\). Then \(\norm{f(\sig)}_\infty=\max_{s\text{ valid}}\abs{f(s)}\), and \(Pg(\sig)P=g(\sig\oplus d(P))\) with \(d(P)=(d_F(P),d_V(P))\).

\emph{Bond graphs.} Let \(G_F\) be the graph with site set \(F\) and one bond \(\{p_e,p'_e\}\) for each edge \(e\), and \(G_V\) the graph with site set \(V\) and one bond \(\{u_e,u'_e\}\) for each edge. Both are the \(L\times L\) torus grid, which is simple and \(4\)-regular for \(L\ge3\). We identify bonds with edges. In either graph, for a site set \(d\), write \(\Ein(d)\) for the bonds with both ends in \(d\), \(\partial_Ed\) for the bonds with exactly one end in \(d\), and \(\Eout(d)\) for the remaining bonds. The \emph{components} of \(d\) are the connected components of the graph \((d,\Ein(d))\); for a component \(c\) put \(m_c=\abs{\Ein(c)}\). Since no bond joins two components, \(\partial_Ed\) is the disjoint union of the sets \(\partial_Ec\), and \(\abs{\partial_Ec}=4\abs c-2m_c\).

\emph{Pair-toggle operators.} For a configuration \(s\) of a bond graph and a bond \(b=\{p,q\}\), let \(o_b(s)=s_p+s_q\in\{0,1,2\}\) (an integer), let \(s\oplus b\) toggle both \(p\) and \(q\), and set \(S_bf(s)=f(s\oplus b)\) and \(h_b(s)=\one\{o_b(s)=1\}\). For a site set \(d\) and a bond set \(T\), let \(\tau_b=-1\) if \(b\in T\) and \(\tau_b=1\) otherwise, and define
\begin{equation}\label{eq:K}
 (K_{d,T}f)(s)=\sum_b\Big(\tau_b\,\one\{o_b(s)=o_b(s\oplus d)\}\,f(s\oplus b)-f(s)\Big).
\end{equation}
Since \(\abs b=2\), the operator \(K_{d,T}\) preserves the parity of \(\abs s\).

\subsection{The random-Clifford form}

\begin{lemma}[Random-Clifford form]\label{lem:clifford}
For every edge \(e\), with \(V_e=e^{i\pi(B_{p_e}+B_{p'_e})/4}\) and \(U_j=X_eV_e^{-j}\),
\[
 \cL^X_e(O)=h_0\Big(\frac14\sum_{j=0}^{3}U_j^\dagger OU_j-O\Big).
\]
Since \(e^{i\pi B/4}=(I+iB)/\sqrt2\) for a Pauli operator \(B\), \(V_e\) is a Clifford unitary. The same holds for \(\cL^Z_e\) with \(Z_e\) and the stars at the endpoints of \(e\).
\end{lemma}

\begin{proof}
Let \(S=B_{p_e}+B_{p'_e}\), with spectrum in \(\{-2,0,2\}\); the projections \(P^X_{e,\omega}\) are its spectral projections. In an eigenbasis of \(S\) with eigenvalues \(s_a\), \((V_e^jYV_e^{-j})_{ab}=e^{i\pi j(s_a-s_b)/4}Y_{ab}\), and \(s_a-s_b\in\{0,\pm2,\pm4\}\). The average of \(e^{i\pi jk/4}\) over \(j=0,\dots,3\) is \(1\) for \(k=0\) and \(0\) for \(k\in\{\pm2,\pm4\}\). Hence \(\mathcal D^X_e(Y)=\frac14\sum_jV_e^jYV_e^{-j}\), and \eqref{eq:pinching} gives the claim, since \(V_e^jX_eOX_eV_e^{-j}=U_j^\dagger OU_j\).
\end{proof}

\subsection{Pauli cosets}

\begin{lemma}[Pauli-coset decomposition]\label{lem:coset}
Let \(P=P(x,z)\in\cP\) and \(f\) a function on valid syndromes. Then
\[
 \cL\big(Pf(\sig)\big)=h_0\,P\,(M_Pf)(\sig),\qquad M_P=K^F_{d_F(P),z}\otimes I+I\otimes K^V_{d_V(P),x},
\]
where \(K^F\) acts on \(s_F\) with the bonds of \(G_F\), and \(K^V\) on \(s_V\) with the bonds of \(G_V\). Consequently \(e^{t\cL}(Pf(\sig))=P\,(e^{h_0tM_P}f)(\sig)\), and
\[
 \norm{e^{t\cL}(P)}_\infty=\max_{s\text{ valid}}\big\lvert(e^{h_0tM_P}\one)(s)\big\rvert
 =\max_{s_F\text{ even}}\big\lvert(e^{h_0tK^F_{d_F(P),z}}\one)(s_F)\big\rvert\cdot\max_{s_V\text{ even}}\big\lvert(e^{h_0tK^V_{d_V(P),x}}\one)(s_V)\big\rvert .
\]
\end{lemma}

\begin{proof}
Fix an edge \(e\), with bond \(b=\{p_e,p'_e\}\) of \(G_F\), and write \(d=d_F(P)\). First, \(X_ePX_e=\tau_bP\) with \(T=z\), and \(X_e\Pi_sX_e=\Pi_{s\oplus b}\) since \(X_e\) anticommutes exactly with \(B_{p_e}\) and \(B_{p'_e}\); hence \(X_ePf(\sig)X_e=\tau_bP\,(S_bf)(\sig)\). Second, the projections \(P^X_{e,\omega}\) are functions of \(\sig\): with \(\mathsf b(s)=(-1)^{s_{p_e}}+(-1)^{s_{p'_e}}=2-2o_b(s)\), \(P^X_{e,\omega}=\one\{-2\mathsf b(\sig)=\omega\}\). For any function \(g\) of the syndromes, \(P^X_{e,\omega}Pg(\sig)P^X_{e,\omega}=P\,g(\sig)\,P^X_{e,\omega}(\sig\oplus d)\,P^X_{e,\omega}(\sig)\), so
\[
 \mathcal D^X_e\big(Pg(\sig)\big)=P\,g(\sig)\,\one\{o_b(\sig)=o_b(\sig\oplus d)\}.
\]
By \eqref{eq:pinching}, \(\cL^X_e(Pf(\sig))=h_0P[\tau_b\one\{o_b(\sig)=o_b(\sig\oplus d)\}(S_bf)(\sig)-f(\sig)]\). Summing over \(e\) gives the \(K^F\) term. The \(Z\)-terms give the \(K^V\) term in the same way, since \(Z_ePZ_e=-P\) exactly when \(e\in x\). The operators \(K\) preserve parities, so \(M_P\) acts on functions of valid syndromes, and the span of \(\{Pf(\sig)\}\) is invariant under \(\cL\). The norm identity follows from \(\norm{Pg(\sig)}_\infty=\norm{g(\sig)}_\infty\) and from the product structure of \(e^{h_0tM_P}\one\), since the set of valid syndromes is a product of the even sets in the two sectors.
\end{proof}

\subsection{An exact product formula}

\begin{lemma}[Product formula]\label{lem:product}
Let \(G\) be \(G_F\) or \(G_V\), \(d\) a site set and \(T\) a bond set. For \(t\ge0\),
\[
 \sup_s\big\lvert(e^{tK_{d,T}}\one)(s)\big\rvert=e^{-t\abs{\partial_Ed}}\,e^{-2t\abs{T\cap\Eout(d)}}\prod_c\mathcal S_c(t),
\]
the product running over the components \(c\) of \(d\), where \(\mathcal S_c(t)=\max_{u\in\F^c}\abs{(e^{t(A_c-m_c)}\one)(u)}\) and \(A_c=\sum_{b\in\Ein(c)}\tau_bh_bS_b\) acts on functions of \(s|_c\). Moreover:
\begin{enumerate}
\item[(i)] \(\mathcal S_c\equiv1\) if \(\abs c=1\);
\item[(ii)] if \(c\) is a single bond \(b\), then \(\mathcal S_c(t)=1\) for \(b\notin T\) and \(\mathcal S_c(t)=e^{-t}\) for \(b\in T\);
\item[(iii)] in general \(\mathcal S_c(t)\le\min\{1,2^{\abs c/2}e^{-t\Delta_c}\}\), where \(\Delta_c=m_c-\lambda_{\max}(A^+_c)\) and \(A_c^+\) is \(A_c\) with every \(\tau_b\) replaced by \(1\);
\item[(iv)] if \(d\) is not the set of all sites, the supremum over \(s\) of even weight is the same.
\end{enumerate}
\end{lemma}

\begin{proof}
Classify the bonds in \eqref{eq:K}. If \(b\in\partial_Ed\), exactly one end of \(b\) is toggled by \(\oplus d\), so \(o_b(s\oplus d)=o_b(s)\pm1\) and the indicator vanishes. If \(b\in\Ein(d)\), then \(o_b(s\oplus d)=2-o_b(s)\), and equality means \(h_b(s)=1\). If \(b\in\Eout(d)\), the indicator is \(1\). Hence
\[
 K_{d,T}=-\abs{E}+\sum_{b\in\Eout(d)}\tau_bS_b+\sum_cA_c .
\]
The operators \(S_b\) with \(b\in\Eout(d)\) act on \(s|_{d^c}\), each \(A_c\) acts on \(s|_c\), and \(h_bS_b=S_bh_b\); so all these terms commute. Since \(S_b\one=\one\), \(e^{t\tau_bS_b}\one=(\cosh t+\tau_b\sinh t)\one=e^{\tau_bt}\one\). Therefore \(e^{tK_{d,T}}\one\) equals \(e^{-t\abs E}e^{t\abs{\Eout(d)}-2t\abs{T\cap\Eout(d)}}\) times the product over \(c\) of the functions \(e^{tA_c}\one\) of the disjoint variables \(s|_c\). Using \(\abs E-\abs{\Eout(d)}=\abs{\partial_Ed}+\sum_cm_c\), the supremum of the product is the product of the suprema, which is the formula.

For (i), \(A_c=0\) and \(m_c=0\). For (ii), on the configurations \(\{01,10\}\) of \(c\) the vector \((1,1)\) is an eigenvector of \(\tau_bh_bS_b-1\) with eigenvalue \(\tau_b-1\in\{0,-2\}\), and on \(\{00,11\}\) the operator equals \(-1\). For (iii), distinct bonds of a simple graph give distinct matrix entries, so the power series shows \(\abs{e^{t(A_c-m_c)}\one}\le e^{t(A_c^+-m_c)}\one\) entrywise. The operator \(A^+_c-m_c=\sum_b(h_bS_b-1)\) has nonnegative off-diagonal entries and row sums \(\sum_b(h_b-1)\le0\), so \(e^{t(A^+_c-m_c)}\one\le\one\). Since \(A^+_c\) is real symmetric, \(\norm{e^{t(A^+_c-m_c)}\one}_\infty\le\norm{e^{t(A^+_c-m_c)}\one}_2\le e^{-t\Delta_c}\norm{\one}_2=2^{\abs c/2}e^{-t\Delta_c}\). For (iv), the outer factor does not depend on \(s\), and a site outside \(d\) can be used to fix the parity of \(s\) without changing \(s|_d\).
\end{proof}

\subsection{Hopping inside a component}

Write \(a=1-2^{-1/2}\approx0.293\).

\begin{lemma}[Pairing bound]\label{lem:pairing}
Let \(c\) be a connected simple graph with \(m\ge1\) edges and \(A^+_c=\sum_{b\in E(c)}h_bS_b\) acting on functions on \(\F^{V(c)}\). Then \(\norm{A^+_c}\le\sqrt2\lfloor m/2\rfloor+(m\bmod2)\). Hence \(\Delta_c=m-\lambda_{\max}(A^+_c)\ge(2-\sqrt2)\lfloor m/2\rfloor\ge a(m-1)\).
\end{lemma}

\begin{proof}
First, the edges of \(c\) split into \(\lfloor m/2\rfloor\) pairs of edges sharing a vertex and at most one single edge. To see this, fix a spanning tree rooted at \(r\) and assign each non-tree edge to one of its endpoints. Process the vertices \(v\ne r\) in order of nonincreasing depth, and let \(U(v)\) consist of the still unpaired edges at \(v\): those assigned to \(v\) and the tree edges passed up from the children of \(v\). If \(\abs{U(v)}\) is even, pair \(U(v)\) arbitrarily and pass the tree edge from \(v\) to its parent up to the parent; if \(\abs{U(v)}\) is odd, pair \(U(v)\) together with that tree edge. At \(r\), pair \(U(r)\), leaving at most one edge. Every edge is used once, and both edges of a pair contain the vertex at which they were paired.

For a pair \(b=\{p,r\}\), \(b'=\{r,q\}\), the operator \(h_bS_b+h_{b'}S_{b'}\) acts on the sites \(p,r,q\) and preserves the number of occupied sites. It vanishes on occupation numbers \(0\) and \(3\). On occupation number \(1\), in the basis \(100,010,001\), it is the adjacency matrix of a path on three vertices, with eigenvalues \(0,\pm\sqrt2\); on occupation number \(2\) it is the same path on \(110,101,011\). So its norm is \(\sqrt2\), while \(\norm{h_bS_b}=1\) for a single edge. The triangle inequality gives the bound, and \((2-\sqrt2)\lfloor m/2\rfloor\ge(2-\sqrt2)(m-1)/2=a(m-1)\).
\end{proof}

\begin{definition}[Weights]\label{def:weight}
For a site set \(d\) and a bond set \(T\) of \(G_F\) or \(G_V\), let
\[
 w(d,T)=\abs{\partial_Ed}+2\abs{T\cap\Eout(d)}+\sum_c\kappa_c,\qquad
 \kappa_c=\begin{cases}0,&\abs c=1,\\ [b\in T],&c\text{ a single bond }b,\\ (2-\sqrt2)\lfloor m_c/2\rfloor,&\abs c\ge3,\end{cases}
\]
and \(\pi(d)=\prod_{c:\abs c\ge3}2^{\abs c/2}\le2^{\abs d/2}\). For \(P=P(x,z)\in\cP\) let \(w(P)=w(d_F(P),z)+w(d_V(P),x)\) and \(\Omega_t(P)=\pi(d_F(P))\,\pi(d_V(P))\,e^{-h_0tw(P)}\).
\end{definition}

\begin{corollary}\label{cor:pauli-decay}
For every \(P\in\cP\) and \(t\ge0\), \(\norm{e^{t\cL}(P)}_\infty\le\Omega_t(P)\).
\end{corollary}

\begin{proof}
Combine Lemma~\ref{lem:coset}, Lemma~\ref{lem:product} with (i)--(iii), and Lemma~\ref{lem:pairing}; the supremum over valid syndromes is at most the supremum over all configurations.
\end{proof}

\section{\texorpdfstring{\(\chi^2\)}{Chi-squared} bounds with a reference system}\label{sec:chi2}

For states \(\omega,\tau\) with \(\supp\omega\subseteq\supp\tau\), let
\[
 \chi^2(\omega\Vert\tau)=\tr\big[(\omega-\tau)\tau^{-1/2}(\omega-\tau)\tau^{-1/2}\big],
\]
with \(\tau^{-1/2}\) the inverse on \(\supp\tau\). This is the member \(\alpha=\frac12\) of the family of \(\chi^2\)-divergences of Temme et al.\ \cite[eq.~(7)]{tkrwv}.

\begin{lemma}[\(\chi^2\) bound with a reference]\label{lem:chi2}
Let \(\sigma\) be a full-rank state on \(\C^D\). Let \(F_0=I\) and \(F_1,\dots,F_{D^2-1}\) form a basis of Hermitian matrices orthonormal for \(\langle A,B\rangle_\sigma=\tr(A\sigma^{1/2}B\sigma^{1/2})\). Let \(T\) be a channel on \(M_D\) with Heisenberg dual \(T^\dagger\). Let \(R\) be a finite-dimensional Hilbert space, \(\psi\in\C^D\otimes R\) a unit vector, \(\rho_R=\tr_1\lvert\psi\rangle\langle\psi\rvert\), \(\omega=(T\otimes\id_R)(\lvert\psi\rangle\langle\psi\rvert)\) and \(\tau=\sigma\otimes\rho_R\). Then \(\supp\omega\subseteq\supp\tau\) and
\[
 \chi^2(\omega\Vert\tau)=\sum_{\alpha\ge1}\tr\big(A_\alpha\rho_R^{-1/2}A_\alpha\rho_R^{-1/2}\big)\le\sum_{\alpha\ge1}\norm{T^\dagger(F_\alpha)}_\infty^2,
 \qquad A_\alpha=\tr_1\big[(T^\dagger(F_\alpha)\otimes I)\lvert\psi\rangle\langle\psi\rvert\big].
\]
\end{lemma}

\begin{proof}
The form \(\langle\cdot,\cdot\rangle_\sigma\) is real and positive definite on Hermitian matrices, since \(\langle A,A\rangle_\sigma=\norm{\sigma^{1/4}A\sigma^{1/4}}_2^2\), so a basis as stated exists (start from \(\langle I,I\rangle_\sigma=\tr\sigma=1\)); it is also a basis of \(M_D\) over \(\C\). Put \(G_\alpha=\sigma^{1/2}F_\alpha\sigma^{1/2}\), so that \(\tr(F_\beta G_\alpha)=\delta_{\alpha\beta}\) and \(G_0=\sigma\). Every operator \(Y\) on \(\C^D\otimes R\) can then be written as \(Y=\sum_\alpha G_\alpha\otimes\tr_1[(F_\alpha\otimes I)Y]\).

Restrict \(R\) to \(\supp\rho_R\), and let \(\Pi^\perp\) project onto its orthogonal complement in the original space. Since \(T\) is trace preserving, \(\tr_1\omega=\rho_R\); hence \(\tr[(I\otimes\Pi^\perp)\omega]=0\), and positivity of \(\omega\) gives \(\omega(I\otimes\Pi^\perp)=0\). So \(\supp\omega\subseteq\C^D\otimes\supp\rho_R=\supp\tau\).

By duality, \(\tr_1[(F_\alpha\otimes I)\omega]=A_\alpha\), which is Hermitian, and \(A_0=\rho_R\) because \(T^\dagger(I)=I\). Thus \(\omega-\tau=\sum_{\alpha\ge1}G_\alpha\otimes A_\alpha\). With \(\tau^{-1/2}=\sigma^{-1/2}\otimes\rho_R^{-1/2}\) and \(\tr(G_\alpha\sigma^{-1/2}G_\beta\sigma^{-1/2})=\tr(\sigma^{1/2}F_\alpha\sigma^{1/2}F_\beta)=\delta_{\alpha\beta}\), the identity follows.

For the bound, write \(\psi=\sum_i\sqrt{\lambda_i}\,\xi_i\otimes r_i\) in Schmidt form with \(\lambda_i>0\), and let \(Y\) be Hermitian. Then \(A:=\tr_1[(Y\otimes I)\lvert\psi\rangle\langle\psi\rvert]=\sum_{i,j}\sqrt{\lambda_i\lambda_j}\,\langle \xi_j|Y|\xi_i\rangle\,\lvert r_i\rangle\langle r_j\rvert\) and \(\rho_R=\sum_i\lambda_i\lvert r_i\rangle\langle r_i\rvert\), so
\[
 \tr\big(A\rho_R^{-1/2}A\rho_R^{-1/2}\big)=\sum_{i,j}\sqrt{\lambda_i\lambda_j}\,\abs{\langle \xi_i|Y|\xi_j\rangle}^2
 \le\sum_{i,j}\frac{\lambda_i+\lambda_j}2\abs{\langle \xi_i|Y|\xi_j\rangle}^2\le\norm{Y}_\infty^2\sum_i\lambda_i=\norm Y_\infty^2,
\]
using \(\sum_j\abs{\langle \xi_i|Y|\xi_j\rangle}^2\le\norm{Y\xi_i}^2\) for the orthonormal family \((\xi_j)\). Apply this with \(Y=T^\dagger(F_\alpha)\).
\end{proof}

\begin{lemma}[{\cite[Lemma~5]{tkrwv}}]\label{lem:trace-chi2}
If \(\omega,\tau\) are states with \(\supp\omega\subseteq\supp\tau\), then \(\norm{\omega-\tau}_1\le\chi^2(\omega\Vert\tau)^{1/2}\).
\end{lemma}

\begin{proof}
For completeness, here is the short argument; the same computation appears in the proof of \cite[Proposition~V.3]{srw}. Work on \(\supp\tau\), let \(Y=\omega-\tau\) and \(U=\operatorname{sgn}Y\), so that \(\norm Y_1=\tr(YU)\) and \(U^2\le I\). By the Cauchy--Schwarz inequality,
\[
 \tr(YU)=\tr\big[(\tau^{-1/4}Y\tau^{-1/4})(\tau^{1/4}U\tau^{1/4})\big]\le\chi^2(\omega\Vert\tau)^{1/2}\,\norm{\tau^{1/4}U\tau^{1/4}}_2,
\]
and \(\norm{\tau^{1/4}U\tau^{1/4}}_2^2=\tr(\tau^{1/2}U\tau^{1/2}U)\le\norm{\tau^{1/2}U}_2\norm{U\tau^{1/2}}_2\le\tr\tau=1\).
\end{proof}

\begin{lemma}[Diamond norm and reference systems]\label{lem:diamond}
Let \(\Psi\) be a Hermiticity-preserving linear map on \(M_D\). Then
\[
 \norm{\Psi}_\dmd=\sup_R\ \sup_{\psi}\ \norm{(\Psi\otimes\id_R)(\lvert\psi\rangle\langle\psi\rvert)}_1,
\]
over finite-dimensional Hilbert spaces \(R\) and unit vectors \(\psi\in\C^D\otimes R\). The supremum over all states \(\rho\) on \(\C^D\otimes R\) has the same value.
\end{lemma}

This is standard (see \cite[Chapter~3]{watrous}); we include a proof.

\begin{proof}
Write \(\mathcal R\) for the right side, and recall \(\norm\Psi_\dmd=\max\{\norm{(\Psi\otimes\id_{M_D})(X)}_1:\norm X_1\le1\}\). By convexity of the trace norm, the supremum over states equals \(\mathcal R\). A unit vector \(\psi\in\C^D\otimes R\) has Schmidt rank at most \(D\), so \(\psi=(I\otimes J)\psi'\) for some \(\psi'\in\C^D\otimes\C^D\) and an isometry \(J:\C^D\to R\); hence \(\norm{(\Psi\otimes\id)(\lvert\psi\rangle\langle\psi\rvert)}_1=\norm{(\Psi\otimes\id)(\lvert\psi'\rangle\langle\psi'\rvert)}_1\le\norm\Psi_\dmd\), and \(\mathcal R\le\norm\Psi_\dmd\). Conversely, let \(\norm X_1\le1\) on \(\C^D\otimes\C^D\) and put \(\tilde X=\lvert0\rangle\langle1\rvert\otimes X+\lvert1\rangle\langle0\rvert\otimes X^\dagger\), a Hermitian operator with \(\norm{\tilde X}_1=2\norm X_1\le2\). Since \(\Psi\) preserves Hermiticity, \((\id_2\otimes\Psi\otimes\id)(\tilde X)=\lvert0\rangle\langle1\rvert\otimes Y+\lvert1\rangle\langle0\rvert\otimes Y^\dagger\) with \(Y=(\Psi\otimes\id)(X)\), whose trace norm is \(2\norm Y_1\). Writing \(\tilde X=X_+-X_-\) with \(X_\pm\ge0\) and \(\tr X_++\tr X_-\le2\), we get \(2\norm Y_1\le2\mathcal R\), with the reference system \(\C^2\otimes\C^D\).
\end{proof}

\begin{corollary}[Pauli sum]\label{cor:paulisum}
For every \(t\ge0\), \(d(t)\le d^\dmd(t)\le\frac12\big(\sum_{P\in\cP\setminus\{I\}}\norm{e^{t\cL}(P)}_\infty^2\big)^{1/2}\).
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:diamond} to \(\Psi=\Phi_t-\Phi_\infty\), for which \((\Psi\otimes\id_R)(\rho)=(\Phi_t\otimes\id_R)(\rho)-\rho_\infty\otimes\tr_\cH\rho\); this also proves \eqref{eq:dmd-ref}. For a pure input, use Lemma~\ref{lem:chi2} with \(\sigma=\rho_\infty\), \(T=\Phi_t\) and the basis \(\cP\), which is orthonormal for \(\langle\cdot,\cdot\rangle_{\rho_\infty}\) because \(\tr(PQ)=2^n\delta_{PQ}\), and then Lemma~\ref{lem:trace-chi2}.
\end{proof}

\section{The Peierls lemma and the upper bound}\label{sec:peierls}

\begin{lemma}[Per-sector bounds]\label{lem:sector}
In the \(L\times L\) torus grid \(G_F\) or \(G_V\):
\begin{enumerate}
\item[(i)] for every site set \(d\), \(\abs{\partial_Ed}+\sum_c\kappa_c\ge a\abs d\);
\item[(ii)] if \(L\ge15\) and \(d\ne\emptyset\) has even size, then \(w(d,T)\ge6\) for every \(T\), and \(w(d,T)<8\) only if \(d\) is a single bond \(b\) (a \emph{domino}), in which case \(w(d,T)=6+2\abs{T\cap\Eout(d)}+[b\in T]\).
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(\partial_Ed\) is the disjoint union of the \(\partial_Ec\), it suffices to bound \(\zeta_c=\abs{\partial_Ec}+\kappa_c\) for each component, using \(\abs{\partial_Ec}=4\abs c-2m_c\) and \(m_c\le2\abs c\).
\begin{itemize}
\item[(1)] If \(\abs c=1\), then \(\zeta_c=4\).
\item[(2)] If \(\abs c=2\), then \(\zeta_c=6+[b\in T]\ge6\).
\item[(3)] If \(3\le\abs c\le L-1\), then \(\abs{\partial_Ec}\ge8\). Indeed, each row of the grid (a cycle of \(L\) horizontal bonds) that meets \(c\) meets it in a proper nonempty subset, so it contains at least two bonds of \(\partial_Ec\); likewise for columns, whose bonds are disjoint from those of the rows. The numbers of rows and columns meeting \(c\) have product at least \(\abs c\), so \(\abs{\partial_Ec}\ge4\sqrt{\abs c}>6\), and \(\abs{\partial_Ec}\) is even.
\item[(4)] If \(\abs c\ge3\), Lemma~\ref{lem:pairing} gives \(\kappa_c\ge a(m_c-1)\), so \(\zeta_c\ge4\abs c-(2-a)m_c-a\ge2a\abs c-a\). If moreover \(\abs c\ge L\ge15\), this is at least \(29a>8\).
\end{itemize}
Each of (1), (2), (4) gives \(\zeta_c\ge a\abs c\), which proves (i). For (ii), the term \(2\abs{T\cap\Eout(d)}\) is nonnegative. If \(d\) has at least two components, then \(\sum_c\zeta_c\ge8\). If \(d\) is connected, then either \(\abs d=2\), which is (2), or \(\abs d\ge4\), and then (3) or (4) gives \(\zeta_c\ge8\).
\end{proof}

Two facts about short cycles will be used. Call \(z\subseteq E\) a \emph{cycle} if every vertex meets \(z\) in an even number of edges, and \(x\subseteq E\) a \emph{cocycle} if every plaquette does.

\begin{lemma}[Short cycles]\label{lem:cycles}
Let \(L\ge6\). A nonempty cycle \(z\) has \(\abs z\ge4\), with equality if and only if \(z=\partial p\) for a plaquette \(p\); otherwise \(\abs z\ge6\). Likewise a nonempty cocycle \(x\) has \(\abs x\ge4\), with equality if and only if \(x=\delta v\) for a vertex \(v\); otherwise \(\abs x\ge6\).
\end{lemma}

\begin{proof}
If \(z\) is not null-homologous, it crosses each of the \(L\) disjoint vertical (or each of the \(L\) horizontal) dual lines an odd number of times, so \(\abs z\ge L\ge6\). Otherwise \(z\) is the edge boundary, in \(G_F\), of a set \(S\) of plaquettes with \(\emptyset\ne S\ne F\), and \(\abs z\) is even. Call a row or column of \(G_F\) \emph{partial} if it meets both \(S\) and its complement, and let \(n_{\mathrm r}\) and \(n_{\mathrm c}\) be the numbers of partial rows and columns; then \(\abs z\ge2(n_{\mathrm r}+n_{\mathrm c})\), since rows and columns have disjoint bond sets. If \(n_{\mathrm r}=0\), then \(S\) is a union of rows, some row lies in \(S\) and some row misses it, so every column is partial and \(\abs z\ge2L\); likewise if \(n_{\mathrm c}=0\). So we may assume \(n_{\mathrm r},n_{\mathrm c}\ge1\), which gives \(\abs z\ge4\).

Suppose \(n_{\mathrm r}=n_{\mathrm c}=1\). If some row lies in \(S\) and another row misses \(S\), every column is partial, which is impossible; so either no row lies in \(S\) or no row misses \(S\). Replacing \(S\) by its complement, which does not change \(z\), we may assume that no row lies in \(S\). Then \(S\) lies in the single partial row. A column meets this row in one site, so no column lies in \(S\), and every column meeting \(S\) is partial. As \(n_{\mathrm c}=1\), \(S\) meets a single column, so \(S\) is a single plaquette and \(z=\partial p\). In all other cases \(n_{\mathrm r}+n_{\mathrm c}\ge3\) or \(\abs z\ge2L\), so \(\abs z\ge6\). The statement for cocycles is the same argument with the roles of \(G_F\) and \(G_V\) exchanged.
\end{proof}

Call two edges \(e,e'\) \emph{linked}, \(e\approx e'\), if some plaquette containing \(e\) equals, or shares an edge with, some plaquette containing \(e'\), or if some endpoint of \(e\) equals, or is adjacent to, some endpoint of \(e'\). Two linked edges have endpoints at \(\ell^\infty\)-distance at most \(2\). For \(L\ge5\) there are at most \(25\) vertices within that distance of each of the two endpoints of an edge, each in at most \(4\) edges; so the maximal number \(\Gamma\) of edges linked to a given edge satisfies \(\Gamma\le2\cdot25\cdot4=200\). A set of edges is \emph{linked-connected} if it is connected for \(\approx\).

\begin{lemma}[Peierls lemma]\label{lem:peierls}
Let \(L\ge15\), \(P=P(x,z)\in\cP\setminus\{I\}\) and \(F_P=\supp P\).
\begin{enumerate}
\item[(i)] \emph{Linear growth:} \(w(P)\ge\frac a4\abs{F_P}\) and \(\pi(d_F(P))\pi(d_V(P))\le4^{\abs{F_P}}\).
\item[(ii)] \emph{Minimum:} \(w(P)\ge8\), with equality if and only if \(P\) belongs to
\[
 \mathcal S_8=\{B_p\}_{p\in F}\cup\{A_v\}_{v\in V}\cup\{X_e,\ X_eB_{p_e}B_{p'_e},\ Z_e,\ Z_eA_{u_e}A_{u'_e}\}_{e\in E},
\]
a set of \(L^2+L^2+4\cdot2L^2=5n\) operators. For \(P\in\mathcal S_8\), \(\norm{e^{t\cL}(P)}_\infty=\Omega_t(P)=e^{-8h_0t}\).
\item[(iii)] \emph{Gap:} if \(P\notin\mathcal S_8\), then \(w(P)\ge9\), and the value \(9\) is attained, for example by \(P(\{e\},\partial p_e)\).
\item[(iv)] \emph{Additivity:} if \(F_P=F_1\sqcup F_2\) with no linked pair between \(F_1\) and \(F_2\), and \(P_i=P(x\cap F_i,z\cap F_i)\), then \(P=P_1P_2\), \(w(P)=w(P_1)+w(P_2)\), and \(\Omega_t(P)=\Omega_t(P_1)\Omega_t(P_2)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write \(d_F=d_F(P)\). An edge of \(z\) outside \(\Eout(d_F)\) has an end in \(d_F\), and at most \(4\abs{d_F}\) edges do. By Lemma~\ref{lem:sector}(i),
\[
 w(d_F,z)\ge a\abs{d_F}+2\abs{z\cap\Eout(d_F)}\ge\tfrac a4\big(\abs z-\abs{z\cap\Eout(d_F)}\big)+2\abs{z\cap\Eout(d_F)}\ge\tfrac a4\abs z .
\]
Symmetrically \(w(d_V,x)\ge\frac a4\abs x\). For the prefactors, \(\abs{d_F}\le2\abs x\) and \(\abs{d_V}\le2\abs z\), so \(\pi(d_F)\pi(d_V)\le2^{\abs x+\abs z}\le4^{\abs{F_P}}\).

(ii) and (iii). Note that \(d_V(P)=\emptyset\) means that \(z\) is a cycle and \(d_F(P)=\emptyset\) that \(x\) is a cocycle. We distinguish four cases.

\emph{Case A: \(d_F=d_V=\emptyset\).} Every bond is outer in both sectors, so \(w(P)=2\abs z+2\abs x\). By Lemma~\ref{lem:cycles}, \(w\ge8\), with equality exactly for \(P=B_p\) (\(x=\emptyset\), \(z=\partial p\)) and \(P=A_v\); otherwise \(w\ge12\). In particular, a logical operator has \(w\ge2L\).

\emph{Case B: \(d_F\ne\emptyset\), \(d_V=\emptyset\).} Then \(x\ne\emptyset\) and \(w=w(d_F,z)+2\abs x\). If \(d_F\) is not a domino, Lemma~\ref{lem:sector}(ii) gives \(w\ge10\). Let \(d_F=\{p,p'\}\) be a domino, with shared edge \(e\). If \(\abs x\ge2\), then \(w\ge6+4\). If \(\abs x=1\), then \(x=\{e\}\), the only edge whose two plaquettes are \(p,p'\); so \(w=8+2\abs{z\cap\Eout(d_F)}+[e\in z]\). If \(z\cap\Eout(d_F)\ne\emptyset\), then \(w\ge10\). Otherwise \(z\) is a cycle contained in \(\partial p\cup\partial p'\), a connected graph with \(7\) edges and \(6\) vertices whose cycle space is \(\{\emptyset,\partial p,\partial p',\partial p\oplus\partial p'\}\). Hence \(w=8\) for \(z\in\{\emptyset,\partial p\oplus\partial p'\}\), that is \(P\in\{X_e,X_eB_pB_{p'}\}\), and \(w=9\) for \(z\in\{\partial p,\partial p'\}\).

\emph{Case B\('\): \(d_F=\emptyset\), \(d_V\ne\emptyset\).} Symmetrically, \(w=8\) exactly for \(P\in\{Z_e,Z_eA_{u_e}A_{u'_e}\}\), and \(w\ge9\) otherwise.

\emph{Case C: both nonempty.} Then \(w\ge6+6=12\) by Lemma~\ref{lem:sector}(ii).

For \(P\in\mathcal S_8\), every component in either sector has at most two sites and no single-bond component is twisted (it is the bond \(e\), and \(e\notin z\), respectively \(e\notin x\)). Hence \(\pi=1\), and Lemma~\ref{lem:product}, including (iv), holds with equality in both sectors; Lemma~\ref{lem:coset} then gives \(\norm{e^{t\cL}(P)}_\infty=e^{-8h_0t}\).

(iv) Let \(\mathrm{Pl}(F_i)\) be the set of plaquettes containing an edge of \(F_i\). By assumption, \(\mathrm{Pl}(F_1)\) and \(\mathrm{Pl}(F_2)\) are disjoint, and no plaquette of one shares an edge with a plaquette of the other. Since \(d_F(P)=d_F(P_1)\oplus d_F(P_2)\) with \(d_F(P_i)\subseteq\mathrm{Pl}(F_i)\), the set \(d_F(P)\) is the disjoint union of \(d_1=d_F(P_1)\) and \(d_2=d_F(P_2)\), with no bond between them. So \(\partial_Ed_F(P)=\partial_Ed_1\sqcup\partial_Ed_2\), and the components of \(d_F(P)\) are those of \(d_1\) and of \(d_2\). An inner bond of \(d_1\) is an edge both of whose plaquettes lie in \(\mathrm{Pl}(F_1)\), so it is not in \(z\cap F_2\); hence the twist of each single-bond component is unchanged. An edge of \(z\cap F_1\) has both plaquettes in \(\mathrm{Pl}(F_1)\), so it has no end in \(d_2\); hence \(z\cap\Eout(d_F(P))=(z\cap F_1\cap\Eout(d_1))\sqcup(z\cap F_2\cap\Eout(d_2))\). Thus \(w(d_F(P),z)=w(d_1,z\cap F_1)+w(d_2,z\cap F_2)\) and \(\pi(d_F(P))=\pi(d_1)\pi(d_2)\). The \(V\)-sector is identical, with endpoints in place of plaquettes. Finally \(P=P_1P_2\) because the supports are disjoint and \(\abs{x\cap z}=\sum_i\abs{x\cap z\cap F_i}\).
\end{proof}

\begin{proposition}[Polymer bound]\label{prop:sum}
There are absolute constants \(t_0,C_*<\infty\) such that for \(L\ge15\) and \(h_0t\ge t_0\),
\[
 \sum_{P\in\cP\setminus\{I\}}\norm{e^{t\cL}(P)}^2_\infty\le\exp\big(5n\,e^{-16h_0t}+C_*n\,e^{-18h_0t}\big)-1 .
\]
\end{proposition}

\begin{proof}
Rescale time so that \(h_0=1\). A \emph{polymer} is an operator \(P\in\cP\setminus\{I\}\) with linked-connected support. By Lemma~\ref{lem:peierls}(iv), applied repeatedly to the linked-connected components of \(F_P\), every \(P\ne I\) is a product of polymers with pairwise unlinked supports, one for each component, and \(\Omega_t(P)\) is the product of the values \(\Omega_t(\gamma)\) of these polymers. Distinct \(P\) give distinct sets of polymers. By Corollary~\ref{cor:pauli-decay},
\[
 \sum_{P\ne I}\norm{e^{t\cL}(P)}_\infty^2\le\sum_{P\ne I}\Omega_t(P)^2\le\prod_\gamma\big(1+\Omega_t(\gamma)^2\big)-1\le\exp\Big(\sum_\gamma\Omega_t(\gamma)^2\Big)-1 .
\]
The elements of \(\mathcal S_8\) are polymers and contribute exactly \(5n\,e^{-16t}\). For any other polymer \(\gamma\) with \(\abs{\supp\gamma}=k\), Lemma~\ref{lem:peierls}(i),(iii) give \(\Omega_t(\gamma)^2\le16^ke^{-2t\max(9,ak/4)}\). Fix an edge \(e\). A linked-connected set of \(k\) edges containing \(e\) is determined by a closed walk of length \(2(k-1)\) from \(e\) along a spanning tree, so there are at most \(\Gamma^{2(k-1)}\) of them, and each carries at most \(3^k\) polymers. Let \(A=48\Gamma^2\), \(k_0=36/a\), and \(t_0=2\log(2A)/a\), so that \(Ae^{-at/2}\le\frac12\) for \(t\ge t_0\). Then
\[
 \sum_{\gamma\ni e,\ \gamma\notin\mathcal S_8}\Omega_t(\gamma)^2\le\sum_{k\le k_0}A^ke^{-18t}+\sum_{k>k_0}A^ke^{-akt/2}
 \le\Big(k_0A^{k_0}+A^{k_0}\sum_{j\ge0}2^{-j}\Big)e^{-18t}\le C_*e^{-18t},
\]
with \(C_*=(k_0+2)A^{k_0}\). Here, for \(k>k_0\), we wrote \(A^ke^{-akt/2}=e^{-18t}A^{k_0}(Ae^{-at/2})^{k-k_0}\). Summing over \(e\in E\), each polymer is counted at least once, which gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c) and (d)]
(c) Combine Corollary~\ref{cor:paulisum} and Proposition~\ref{prop:sum} at \(t=t_n+s\), where \(n\,e^{-16h_0t}=e^{-16h_0s}\) and \(n\,e^{-18h_0t}=n^{-1/8}e^{-18h_0s}\).

(d) Let
\[
 s_\varepsilon=\frac1{16h_0}\log\frac{6}{\log(1+4\varepsilon^2)},\qquad\text{so that}\qquad 5e^{-16h_0s_\varepsilon}=\tfrac56\log(1+4\varepsilon^2).
\]
For \(L\) large, \(C_*n^{-1/8}e^{-18h_0s_\varepsilon}\le\frac16\log(1+4\varepsilon^2)\) and \(h_0(t_n+s_\varepsilon)\ge t_0\), so (c) gives \(d^\dmd(t_n+s_\varepsilon)\le\frac12(4\varepsilon^2)^{1/2}=\varepsilon\). Since \(d^\dmd\) is nonincreasing, \(\tmix^\dmd(\varepsilon)\le t_n+s_\varepsilon\), and \(\tmix\le\tmix^\dmd\) because \(d\le d^\dmd\). For the lower bound, let \(L\ge3\) and \(0\le t<t_n-\frac1{16h_0}\log\frac{24}{1-\varepsilon}\). Part (a), proved in Section~\ref{sec:lower}, with \(s=t-t_n\) gives \(d(t)\ge1-24e^{16h_0s}>\varepsilon\). Hence \(\tmix(\varepsilon)\ge t_n-\frac1{16h_0}\log\frac{24}{1-\varepsilon}\), which is trivial when the right side is negative.
\end{proof}

\section{The lower bounds}\label{sec:lower}

\begin{lemma}[Syndrome law]\label{lem:law}
Let \(\theta=e^{-2h_0t}\). Let \(\eta,\eta'\in\{\pm1\}^E\) be independent, each with independent coordinates of mean \(\theta\), and set \(B_p(t)=\prod_{e\in\partial p}\eta_e\) and \(A_v(t)=\prod_{e\in\delta v}\eta'_e\). For every code state \(\rho_0\) and every function \(f\) on valid syndromes, \(\tr\big(f(\sig)\,\Phi_t(\rho_0)\big)=\E f(s(t))\), where \(s(t)\) is the syndrome with plaquette signs \(B_p(t)\) and star signs \(A_v(t)\). Under \(\rho_\infty\), the same holds with \(\theta=0\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:coset} with \(P=I\), \(\cL(f(\sig))=h_0((K^F_{\emptyset,\emptyset}\otimes I+I\otimes K^V_{\emptyset,\emptyset})f)(\sig)\), and \(K_{\emptyset,\emptyset}=\sum_b(S_b-1)\) generates independent toggles of each bond at rate \(1\). A code state has syndrome \(0\), so \(\tr(g(\sig)\rho_0)=g(0)\) for every \(g\), and \(s(t)=\sum_bN_b\,b\) modulo \(2\) in each sector, with independent Poisson variables \(N_b\) of mean \(h_0t\). The parity \((-1)^{N_b}\) has mean \(e^{-2h_0t}\), and plaquette \(p\) is toggled exactly by the bonds of the edges in \(\partial p\). Under \(\rho_\infty\), every valid syndrome has weight \(\tr\Pi_s/2^n=4/2^n\), and this uniform law is the image of uniform \(\eta,\eta'\) under the surjective linear maps \(\F^E\to\{\text{even subsets of }F\}\) and \(\F^E\to\{\text{even subsets of }V\}\).
\end{proof}

\begin{lemma}[Mean and variance]\label{lem:variance}
Let \(W=\sum_pB_p(t)+\sum_vA_v(t)\). Then \(\E W=n\theta^4\) and \(\mathrm{Var}\,W=n\big(1-\theta^8+4\theta^6(1-\theta^2)\big)\le n(1+4\theta^6)\). Under \(\rho_\infty\), \(\E W=0\) and \(\mathrm{Var}\,W=n\).
\end{lemma}

\begin{proof}
\(\E B_pB_q=\theta^{\abs{\partial p\oplus\partial q}}\), which equals \(1\), \(\theta^6\) or \(\theta^8\) according as \(q=p\), \(q\) is one of the four plaquettes sharing an edge with \(p\), or neither (\(L\ge3\)). The two sectors are independent and each has \(L^2=n/2\) terms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Measuring \(\{\Pi_s\}\) is a channel, so \(\frac12\norm{\Phi_t(\rho_0)-\rho_\infty}_1\) is at least the total variation distance between the two syndrome laws of Lemma~\ref{lem:law}, which is at least \(1-\PP_t(W\le n\theta^4/2)-\PP_\infty(W>n\theta^4/2)\). By Chebyshev's inequality and Lemma~\ref{lem:variance}, this is at least
\[
 1-\frac{4n(1+4\theta^6)+4n}{(n\theta^4)^2}\ \ge\ 1-\frac{24}{n\theta^8}.
\]
At \(t=t_n+s\), \(n\theta^8=ne^{-16h_0t}=e^{-16h_0s}\).
\end{proof}

For the Gaussian profile we use a normal approximation for sums with dependency neighbourhoods, proved by Stein's method; we cite it in the form given by Ross \cite[Theorem~3.5 and Proposition~1.2(2), in the numbering of arXiv v1]{ross}. A family \((X_1,\dots,X_N)\) has dependency neighbourhoods \(N_i\ni i\) if \(X_i\) is independent of \(\{X_j\}_{j\notin N_i}\). If \(\E X_i=0\), \(\E X_i^4<\infty\), \(\sigma^2=\mathrm{Var}\sum_iX_i\), \(\bar N=\max_i\abs{N_i}\) and \(Z\) is standard normal, then the Wasserstein distance satisfies
\[
 d_W\Big(\frac1\sigma\sum_iX_i,Z\Big)\le\frac{\bar N^2}{\sigma^3}\sum_i\E\abs{X_i}^3+\frac{\sqrt{26}\,\bar N^{3/2}}{\sqrt\pi\,\sigma^2}\Big(\sum_i\E X_i^4\Big)^{1/2},
\]
and the Kolmogorov distance is at most \((2(2\pi)^{-1/2}d_W)^{1/2}\).

\begin{lemma}[Gaussian approximation]\label{lem:clt}
Fix \(s\in\R\), let \(t=t_n+s\) and \(\mu=e^{-8h_0s}\), so that \(\E W=\sqrt n\,\mu\) and \(\sigma_t^2=\mathrm{Var}\,W=n(1+o(1))\). As \(L\to\infty\),
\[
 \sup_x\Big\lvert\PP_t\Big(\frac{W-\sqrt n\mu}{\sigma_t}\le x\Big)-\G(x)\Big\rvert\to0,\qquad
 \sup_x\Big\lvert\PP_\infty\Big(\frac{W}{\sqrt n}\le x\Big)-\G(x)\Big\rvert\to0 .
\]
\end{lemma}

\begin{proof}
Apply the bound above to the \(n\) variables \(X_p=B_p(t)-\theta^4\) and \(X_v=A_v(t)-\theta^4\). Let \(N_p\) consist of \(p\) and its four neighbouring plaquettes, and similarly for stars. These are dependency neighbourhoods: \(B_p(t)\) is a function of \(\eta|_{\partial p}\), whereas \(\{B_q(t):q\notin N_p\}\) and all \(A_v(t)\) are functions of \(\eta|_{E\setminus\partial p}\) and \(\eta'\), which are independent of \(\eta|_{\partial p}\). So \(\bar N=5\). Since \(\abs{X_i}\le2\), \(\E\abs{X_i}^3\le8\) and \(\E X_i^4\le16\), and the bound is \(O(n/\sigma_t^3+\sqrt n/\sigma_t^2)=O(n^{-1/2})\). The Kolmogorov distance is therefore \(O(n^{-1/4})\). The same argument applies under \(\rho_\infty\), with \(\theta=0\) and \(\sigma^2=n\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Use the threshold \(x_n=\sqrt n\,\mu/2\) in the proof of part (a). By Lemma~\ref{lem:clt}, \(\PP_t(W>x_n)\to\G(\mu/2)\), since \((x_n-\sqrt n\mu)/\sigma_t\to-\mu/2\), and \(\PP_\infty(W>x_n)\to1-\G(\mu/2)\). Hence the total variation distance is at least \(2\G(\mu/2)-1-o(1)\). The law of the syndromes does not depend on the code state, so the bound is uniform over code states.
\end{proof}

\section{Tensor powers}\label{sec:tensor}

In this section \(\cL\) is the Schr\"odinger-picture generator, as in \cite{krw}, and \(T^\dagger_t=e^{t\cL^\dagger}\) is the Heisenberg picture. The spectrum of \(\cL^\dagger\) is the complex conjugate of that of \(\cL\), with Jordan blocks of the same sizes, so the gap \(\bar\lambda\) and the integer \(k\) are the same for both.

\begin{proof}[Proof of Theorem~\ref{thm:tensor}]
(a) The products \(F_{\vec\alpha}=F_{\alpha_1}\otimes\dots\otimes F_{\alpha_n}\) form a Hermitian basis of \(M_d^{\otimes n}\), orthonormal for \(\langle\cdot,\cdot\rangle_{\sigma^{\otimes n}}\), with \(F_{\vec0}=I\). Since \((T_t^{\otimes n})^\dagger=(T_t^\dagger)^{\otimes n}\) and the operator norm is multiplicative on tensor products, and since \(T_t^\dagger(I)=I\),
\[
 \sum_{\vec\alpha\ne\vec0}\norm{(T^\dagger_t)^{\otimes n}(F_{\vec\alpha})}_\infty^2=\prod_{i=1}^n\Big(\sum_{\alpha}\norm{T^\dagger_t(F_\alpha)}^2_\infty\Big)-1=(1+c(t))^n-1\le e^{nc(t)}-1 .
\]
By Lemma~\ref{lem:diamond}, \(\eta_n(t)\) is a supremum over pure inputs on \((\C^d)^{\otimes n}\otimes R\); Lemmas~\ref{lem:chi2} and~\ref{lem:trace-chi2}, applied with \(D=d^n\) and \(\sigma^{\otimes n}\), give \(\eta_n(t)\le\frac12(e^{nc(t)}-1)^{1/2}\).

For the decay of \(c(t)\): for \(\alpha\ge1\), \(\tr(\sigma F_\alpha)=\langle I,F_\alpha\rangle_\sigma=0\). Primitivity means that \(0\) is a simple eigenvalue of \(\cL^\dagger\) with eigenvector \(I\) and that \(X\mapsto\tr(\sigma X)I\) is the corresponding spectral projection. Every other eigenvalue has real part at most \(-\bar\lambda\), so the Jordan form of \(\cL^\dagger\) gives \(\norm{T^\dagger_t(X)-\tr(\sigma X)I}_\infty\le C(1+t)^ke^{-\bar\lambda t}\norm X_\infty\) for all \(t\ge0\). Hence \(c(t)\le C_\cL(1+t)^{2k}e^{-2\bar\lambda t}\) with \(C_\cL=C^2\sum_{\alpha\ge1}\norm{F_\alpha}_\infty^2\).

(b) For \(r>1\), \(n\,c(r\bar t_n)\le C_\cL(1+r\bar t_n)^{2k}n^{1-r}\to0\), so \(\eta_n(r\bar t_n)\to0\). For the lower bound, \(\eta_n(t)\) is at least the trace-norm contraction \(\eta_{\mathrm{tr}}[T_t^{\otimes n}]\) of \cite{krw}, which takes no reference system. By \cite[eq.~(8), using Lemma~8 and Theorem~3]{krw}, restricted to product inputs, for all \(t\ge0\),
\[
 \eta_{\mathrm{tr}}[T_t^{\otimes n}]\ge1-\exp\big(-\tfrac12\ell_\cL^2\,n\,e^{-2\bar\lambda t}\big),
\]
which tends to \(1\) at \(t=r\bar t_n\) with \(r<1\).

(c) If \(k=0\), then at \(t=\bar t_n+s\) we have \(n\,c(t)\le C_\cL e^{-2\bar\lambda s}\) and \(n\,e^{-2\bar\lambda t}=e^{-2\bar\lambda s}\); insert these in (a) and in the last display.
\end{proof}

\begin{remark}
Primitivity, that is a full-rank stationary state, is exactly what the \(\chi^2\) step uses. When the stationary state is pure, Kastoryano, Reeb and Wolf show that the cutoff of \(T_t^{\otimes n}\) can occur at \(\log n/\bar\nu\) for some \(\bar\lambda\le\bar\nu\le2\bar\lambda\) \cite[Proposition~10]{krw}, so the location \(\log n/(2\bar\lambda)\) is specific to the primitive case. Theorem~\ref{thm:main} is the same mechanism in an interacting model: the tensor-product structure of step (a) is replaced by the polymer factorization of Lemma~\ref{lem:peierls}(iv) and Proposition~\ref{prop:sum}, and the location \(\frac1{16h_0}\log n=\log n/(2\cdot8h_0)\) is set by the decay rate \(8h_0\) of the slowest Pauli operators.
\end{remark}

\section{Positive temperature}\label{sec:positive}

Let \(\beta>0\) and let the rates satisfy \(h(\omega)>0\) and \(h(-\omega)=e^{-\beta\omega}h(\omega)\) for \(\omega\in\{-4,0,4\}\). Put \(g_c=h(-4)\), \(g_h=h(0)\) and \(g_a=h(4)=e^{4\beta}g_c\): the rates of pair creation, hopping and pair annihilation.

\emph{The syndrome dynamics.} For a function \(f\) of the syndromes, \(X_ef(\sig)X_e=(S_bf)(\sig)\) with \(b=\{p_e,p'_e\}\), and the projections \(P^X_{e,\omega}\) are functions of \(\sig\) that commute with \(f(\sig)\). Since \(P^X_{e,\omega}=\one\{4o_b(\sig)-4=\omega\}\) (proof of Lemma~\ref{lem:coset}), the Davies generator of Section~\ref{sec:intro} gives
\[
 \cL^X_e\big(f(\sig)\big)=\sum_\omega h(\omega)P^X_{e,\omega}\big((S_bf)(\sig)-f(\sig)\big)=\big(g(o_b(\cdot))\,(S_bf-f)\big)(\sig),
\]
with \(g(0)=g_c\), \(g(1)=g_h\), \(g(2)=g_a\), and likewise for the \(Z\)-terms. So on syndrome observables \(\cL\) acts as the generator \(L^F\otimes I+I\otimes L^V\) of a classical chain in which each bond \(b\) toggles both of its ends at rate \(g(o_b(s))\). We study such a chain on an arbitrary finite graph with sites \(\Lambda\) and bonds \(\mathcal B\), each bond having two distinct ends:
\[
 (\mathcal Qf)(s)=\sum_{b\in\mathcal B}g(o_b(s))\big(f(s\oplus b)-f(s)\big),\qquad s\in\F^\Lambda .
\]
Let \(m=\tanh\beta\), \(\varsigma=(1-m^2)^{1/2}\) and, for \(A\subseteq\Lambda\), \(\tilde\chi_A(s)=\prod_{p\in A}\big((-1)^{s_p}-m\big)/\varsigma\). These are the characters orthonormal for the product measure under which each site is occupied with probability \(e^{-2\beta}/(1+e^{-2\beta})\), which is reversible for \(\mathcal Q\).

\begin{lemma}[Fourier positivity]\label{lem:positivity}
Assume \(g_h\ge\sqrt{g_cg_a}\). Then for every nonempty \(A\subseteq\Lambda\), \(\mathcal Q\tilde\chi_A=\sum_{B\ne\emptyset}M_{AB}\tilde\chi_B\) with \(M_{AB}\ge0\) for all \(B\ne A\). Consequently \(e^{t\mathcal Q}\tilde\chi_A=\sum_{B\ne\emptyset}c_{AB}(t)\tilde\chi_B\) with \(c_{AB}(t)\ge0\), and
\[
 (e^{t\mathcal Q}\tilde\chi_A)(0)=\sum_Bc_{AB}(t)e^{-\beta\abs B}\ge0,\qquad \sup_s\big\lvert(e^{t\mathcal Q}\tilde\chi_A)(s)\big\rvert\le\sum_Bc_{AB}(t)e^{\beta\abs B}.
\]
The assumption holds at every \(\beta\) for the heat-bath rule \(h(\omega)=(1+e^{-\beta\omega})^{-1}\), the Metropolis rule \(h(\omega)=\min(1,e^{\beta\omega})\), and the square-root rule \(h(\omega)=e^{\beta\omega/2}\).
\end{lemma}

\begin{proof}
Fix a bond \(b=\{p,q\}\), write \(x=(-1)^{s_p}\), \(y=(-1)^{s_q}\), and let \(\mathcal Q_b\) be its term in \(\mathcal Q\). The rate is \(r(x,y)=u+v(x+y)+wxy\) with
\[
 u=\tfrac12\big(\tfrac{g_c+g_a}2+g_h\big),\qquad v=\tfrac{g_c-g_a}4,\qquad w=\tfrac12\big(\tfrac{g_c+g_a}2-g_h\big),
\]
and \(\mathcal Q_bf(x,y)=r(x,y)(f(-x,-y)-f(x,y))\). Hence \(\mathcal Q_b(1)=0\), \(\mathcal Q_b(xy)=0\) and \(\mathcal Q_bx=-2ux-2v(1+xy)-2wy\), and symmetrically for \(y\). Pass to \(\tilde x=(x-m)/\varsigma\) and \(\tilde y=(y-m)/\varsigma\). The constant terms are multiples of \(m(u+w)+v(1+m^2)\), which vanishes when \(m=\tanh\beta\) and \(g_a=e^{4\beta}g_c\), as one sees from \(1+e^{4\beta}=2e^{2\beta}\cosh2\beta\), \(1-e^{4\beta}=-2e^{2\beta}\sinh2\beta\) and \(1+m^2=\cosh2\beta/\cosh^2\beta\). Using also \(g_c(1+m)+g_a(1-m)=2g_ce^{2\beta}=2\sqrt{g_cg_a}\), one finds
\begin{align*}
 \mathcal Q_b\tilde x&=-(2u+2vm)\,\tilde x+\big(g_h-\sqrt{g_cg_a}\big)\,\tilde y+\tfrac{\varsigma}2(g_a-g_c)\,\tilde x\tilde y,\\
 \mathcal Q_b(\tilde x\tilde y)&=\tfrac{2m}{\varsigma}\sqrt{g_cg_a}\,(\tilde x+\tilde y)+4mv\,\tilde x\tilde y .
\end{align*}
The off-diagonal coefficients (hopping \(g_h-\sqrt{g_cg_a}\), branching \(\frac\varsigma2(g_a-g_c)\), merging \(\frac{2m}\varsigma\sqrt{g_cg_a}\)) are nonnegative, since \(g_a\ge g_c\) and \(m\ge0\). For general \(A\), write \(\tilde\chi_A=\tilde\chi_{A\setminus b}\cdot\phi\) with \(\phi\in\{1,\tilde x,\tilde y,\tilde x\tilde y\}\); since \(\mathcal Q_b\) only sees \((s_p,s_q)\), \(\mathcal Q_b\tilde\chi_A=\tilde\chi_{A\setminus b}\,\mathcal Q_b\phi\), and the products \(\tilde\chi_{A\setminus b}\tilde\chi_{B'}\) with \(B'\subseteq b\) are distinct basis elements. No bond produces the constant function from \(A\ne\emptyset\). Summing over bonds, \(M\) restricted to nonempty sets has nonnegative off-diagonal entries, so \(e^{tM}\) is entrywise nonnegative. Finally \(\tilde\chi_{\{p\}}(0)=(1-m)/\varsigma=e^{-\beta}\) and \(\abs{\tilde\chi_{\{p\}}}\le(1+m)/\varsigma=e^\beta\).

For the three rules, \(g_h=\frac12\ge(2\cosh2\beta)^{-1}=\sqrt{g_cg_a}\) (heat-bath), \(g_h=1\ge e^{-2\beta}=\sqrt{g_cg_a}\) (Metropolis), and \(g_h=1=\sqrt{g_cg_a}\) (square-root rule).
\end{proof}

In the biased Fourier basis, the syndrome dynamics is therefore a linear system with nonnegative off-diagonal coefficients: a particle, a site of \(B\), hops at rate \(g_h-\sqrt{g_cg_a}\), branches into an adjacent pair, or merges with a neighbour. At \(\beta=0\) with constant rates the off-diagonal coefficients vanish and the characters are eigenfunctions, which is the exact solvability used in Section~\ref{sec:lower}.

\subsection*{Outlook}

We expect cutoff, with a window of order one, for the Davies dynamics of the toric code at small \(\beta>0\), at a location \(\frac1{2r_\beta}\log n\), where \(r_\beta\) is the decay rate of the slowest local observable, coherences included. We have not proved this. A natural route follows the proof of Theorem~\ref{thm:main}. First, extend the computation in the proof of Lemma~\ref{lem:coset}, keeping the rates inside the sum over Bohr frequencies, so as to map each Pauli coset to a classical pair-toggle operator with configuration-dependent rates. Second, use a \(\chi^2\) bound as in Lemma~\ref{lem:chi2}, taken with respect to the Gibbs state and a family of operators built from Pauli cosets and biased characters, to reduce the upper bound to sup-norm decay for these classical operators. Neither step is carried out here, and beyond them three ingredients are missing. The main one is an approximate factorization of their semigroups over well-separated supports, which replaces the exact additivity of Lemma~\ref{lem:peierls}(iv): at \(\beta>0\) the rates couple neighbouring sites. One also needs a locality structure for the index set of that family, which depends on the choice of coset representatives, and a regularity property of the decay of local observables near the cutoff time. Lemma~\ref{lem:positivity} suggests that the positivity of the biased expansion could take over the role that oblivious updates play in information percolation \cite{ls-jams}, which does not apply directly to a pair-toggle chain.


\clearpage
\begin{thebibliography}{10}

\bibitem{ad}
David Aldous and Persi Diaconis.
\newblock Shuffling cards and stopping times.
\newblock \emph{The American Mathematical Monthly}, 93(5):333--348, 1986.
\newblock \doi{10.1080/00029890.1986.11971821}.

\bibitem{afh}
R.~Alicki, M.~Fannes, and M.~Horodecki.
\newblock On thermalization in Kitaev's 2D model.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical}, 42(6):065303, 2009.
\newblock \doi{10.1088/1751-8113/42/6/065303}. \arxiv{0810.4584v1}.

\bibitem{bhs}
Guy Blachar, Jonathan Hermon, and Justin Salez.
\newblock Cutoff on abelian groups.
\newblock Preprint, \arxiv{2611.23180v1}, 2026.

\bibitem{davies}
E.~B. Davies.
\newblock Markovian master equations.
\newblock \emph{Communications in Mathematical Physics}, 39(2):91--110, 1974.
\newblock \doi{10.1007/BF01608389}.

\bibitem{diaconis}
Persi Diaconis.
\newblock The cutoff phenomenon in finite Markov chains.
\newblock \emph{Proceedings of the National Academy of Sciences of the USA}, 93(4):1659--1664, 1996.
\newblock \doi{10.1073/pnas.93.4.1659}.

\bibitem{dgm}
Persi Diaconis, R.~L. Graham, and J.~A. Morrison.
\newblock Asymptotic analysis of a random walk on a hypercube with many dimensions.
\newblock \emph{Random Structures \& Algorithms}, 1(1):51--72, 1990.
\newblock \doi{10.1002/rsa.3240010105}.

\bibitem{ftw}
Amaury Freslon, Lucas Teyssier, and Simeng Wang.
\newblock Cutoff profiles for quantum L\'evy processes and quantum random transpositions.
\newblock \emph{Probability Theory and Related Fields}, 183(3--4):1285--1327, 2022.
\newblock \doi{10.1007/s00440-022-01121-4}. \arxiv{2010.03273v2}.

\bibitem{kb}
Michael J. Kastoryano and Fernando G. S. L. Brand\~ao.
\newblock Quantum Gibbs samplers: the commuting case.
\newblock \emph{Communications in Mathematical Physics}, 344(3):915--957, 2016.
\newblock \doi{10.1007/s00220-016-2641-8}. \arxiv{1409.3435v3}.

\bibitem{krw}
Michael J. Kastoryano, David Reeb, and Michael M. Wolf.
\newblock A cutoff phenomenon for quantum Markov chains.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical}, 45(7):075307, 2012.
\newblock \doi{10.1088/1751-8113/45/7/075307}. \arxiv{1111.2123v2}. Theorem, equation and page numbers refer to arXiv v2.

\bibitem{kt}
Michael J. Kastoryano and Kristan Temme.
\newblock Quantum logarithmic Sobolev inequalities and rapid mixing.
\newblock \emph{Journal of Mathematical Physics}, 54(5):052202, 2013.
\newblock \doi{10.1063/1.4804995}. \arxiv{1207.3261v2}.

\bibitem{kitaev}
A.~Yu. Kitaev.
\newblock Fault-tolerant quantum computation by anyons.
\newblock \emph{Annals of Physics}, 303(1):2--30, 2003.
\newblock \doi{10.1016/S0003-4916(02)00018-0}. \arxiv{quant-ph/9707021v1}.

\bibitem{ls-cpam}
Eyal Lubetzky and Allan Sly.
\newblock Cutoff for general spin systems with arbitrary boundary conditions.
\newblock \emph{Communications on Pure and Applied Mathematics}, 67(6):982--1027, 2014.
\newblock \doi{10.1002/cpa.21489}. \arxiv{1202.4246v3}.

\bibitem{ls-jams}
Eyal Lubetzky and Allan Sly.
\newblock Information percolation and cutoff for the stochastic Ising model.
\newblock \emph{Journal of the American Mathematical Society}, 29(3):729--774, 2016.
\newblock \doi{10.1090/jams/841}. \arxiv{1401.6065v3}.

\bibitem{ross}
Nathan Ross.
\newblock Fundamentals of Stein's method.
\newblock \emph{Probability Surveys}, 8:210--293, 2011.
\newblock \doi{10.1214/11-PS182}. \arxiv{1109.1880v1}.

\bibitem{scg}
Sebastian Stengele, \'Angela Capel, Li Gao, Angelo Lucia, David P\'erez-Garc\'ia, Antonio P\'erez-Hern\'andez, Cambyse Rouz\'e, and Simone Warzel.
\newblock Modified logarithmic Sobolev inequalities for CSS codes.
\newblock \emph{Communications in Mathematical Physics}, 407(9):195, 2026.
\newblock \doi{10.1007/s00220-026-05654-w}. \arxiv{2510.03090v2}.

\bibitem{srw}
Oleg Szehr, David Reeb, and Michael M. Wolf.
\newblock Spectral convergence bounds for classical and quantum Markov processes.
\newblock \emph{Communications in Mathematical Physics}, 333(2):565--595, 2015.
\newblock \doi{10.1007/s00220-014-2188-5}. \arxiv{1301.4827v2}. Proposition and equation numbers refer to arXiv v2.

\bibitem{temme-stab}
Kristan Temme.
\newblock Thermalization time bounds for Pauli stabilizer Hamiltonians.
\newblock \emph{Communications in Mathematical Physics}, 350(2):603--637, 2017.
\newblock \doi{10.1007/s00220-016-2746-0}. \arxiv{1412.2858v2}.

\bibitem{tkrwv}
Kristan Temme, Michael J. Kastoryano, Mary Beth Ruskai, Michael M. Wolf, and Frank Verstraete.
\newblock The \(\chi^2\)-divergence and mixing times of quantum Markov processes.
\newblock \emph{Journal of Mathematical Physics}, 51(12):122201, 2010.
\newblock \doi{10.1063/1.3511335}. \arxiv{1005.2358v3}.

\bibitem{vernier}
Eric Vernier.
\newblock Mixing times and cutoffs in open quadratic fermionic systems.
\newblock \emph{SciPost Physics}, 9(4):049, 2020.
\newblock \doi{10.21468/SciPostPhys.9.4.049}. \arxiv{2004.11788v2}.

\bibitem{watrous}
John Watrous.
\newblock \emph{The Theory of Quantum Information}.
\newblock Cambridge University Press, 2018.
\newblock \doi{10.1017/9781316848142}.

\end{thebibliography}
\end{document}